\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.05in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{HTML}{143856}
\definecolor{accent}{HTML}{006C69}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=accent,urlcolor=accent,
pdfauthor={Kezhuo Yang and Xiaobin Ma},pdftitle={Rank constraints in convex geometry and weighted integration}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}

\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf 1}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\capv}{\mathcal Z}
\newcommand{\ssph}{S^{n-1}}

\newcommand{\rank}{\operatorname{rank}}
\newcommand{\Sph}{S^{n-1}}
\newcommand{\HH}{\mathcal H}
\newcommand{\M}{\mathcal M}
\newcommand{\C}{\mathcal C}

\begin{document}
\begin{center}
{\Large\bfseries\color{ink}Rank constraints in convex geometry\\[3pt]and weighted integration\par}
\vspace{9pt}
\begin{tabular}{@{}c@{\hspace{1.4em}}c@{}}
\href{https://orcid.org/0009-0008-8261-0596}{\textbf{Kezhuo Yang}} &
\href{https://orcid.org/0009-0009-4551-1916}{\textbf{Xiaobin Ma}}\\[2pt]
{\small Shanghai Jiao Tong University} &
{\small South China University of Technology}
\end{tabular}\\[6pt]
{\small Preprint \quad $\cdot$ \quad 27 December 2026}
\end{center}

\begin{abstract}
We study rank constraints on logarithmic variations of weighted
volume. For Liu's weighted cone-volume map on origin-symmetric
bodies we characterize the range by comparing two extremal
mass densities, including endpoint splitting for nonincreasing
weights bounded above and away from zero. The same criterion
applies to a nonsymmetric version obtained by minimizing a
Laplace transform. For products of inverse norms of linear
images we prove a range theorem in which a subspace is charged
for precisely those factors whose row spaces it contains.
On the forward side we reduce a universal slab rescaling
inequality to independent bases. A change of level variable
yields logarithmic Brunn--Minkowski inequalities for heavy-tailed
factors and power marginal inequalities of both signs. We also
describe the range and injectivity of normalized first variations
and reduce a weighted $L_p$ problem to a scalar profile.
We use recent logarithmic Brunn--Minkowski theorems as inputs.
\end{abstract}

\section{The inverse problem}

For a convex body $K$ with $0\in\operatorname{int}K$ let $h_K$
be its support function. Write $N_K$ for the outer unit normal
defined almost everywhere on the boundary. The cone-volume measure
is the pushforward under $N_K$ of
$\langle x,N_K(x)\rangle\,d\mathcal H^{n-1}(x)/n$.
Its mass is $|K|$. We use $p_K$ for its probability normalization
when $K=-K$. For general bodies we will specify a tilted version
of $p_K$ below.

L.~Liu \cite{Lily} asks for a characterization of the measures
\begin{equation}\label{weighted}
 d\nu_K=|K|\,\phi\big(h_K/|K|^{1/n}\big)\,dp_K
 \qquad(K=-K)
\end{equation}
and proves two sufficient conditions in the symmetric setting.
The individual concentration bounds in that work are attributed
there to a manuscript in preparation by Liu and Narayanan
\cite[reference 39]{Lily}. Our comparison uses two nested spaces.
Throughout, $\phi:(0,\infty)\to(0,\infty)$ is continuous and
nonincreasing, with $0<\phi(\infty)\le\phi(0)<\infty$ in the
sense of limits. Put
\[
 g(s)=1/\phi(e^s),\qquad a=g(-\infty),\quad b=g(+\infty).
\]
For a nonzero finite positive measure $\nu$ on the sphere set
$P=\nu/\nu(\ssph)$ and write $P(E)=P(E\cap\ssph)$ for a linear
subspace. Define
\begin{equation}\label{AB}
 A=\max_{E\ne0}\frac{aP(E)}{\dim E},\qquad
 B=\min_{F\ne\R^n}\frac{b(1-P(F))}{n-\dim F}.
\end{equation}
The whole space is included on the left and the zero space
on the right. Compactness of each Grassmannian and upper
semicontinuity of subspace mass give attainment. Call a subspace
$E$ \emph{split} if there is a complementary subspace $E'$ such
that $\supp P\subset E\cup E'$. Complements need not be orthogonal.

\begin{theorem}[Range of the weighted map]\label{range}
Let $\nu$ be even. There is an origin-symmetric convex body
satisfying \eqref{weighted} with $\nu_K=\nu$ precisely in the
following cases.
\begin{enumerate}
\item $A<B$.
\item $A=B$, and every proper nonzero subspace attaining either
extremum in \eqref{AB} is split. If $a<b$, both endpoint values
of $g$ must also be attained at finite arguments.
\end{enumerate}
For strictly decreasing $\phi$ there is exactly one solution
when $A<B$ and none otherwise.
\end{theorem}

For constant weight the condition reduces to the classical
subspace concentration criterion of B\"or\"oczky, Lutwak, Yang
and Zhang \cite{BLYZ}. For $a<b$ and strictly decreasing
$\phi$, one can equivalently require all strict comparisons
\[
 \frac{aP(E)}{\dim E}<
 \frac{b(1-P(F))}{n-\dim F},\qquad 0\ne E\subseteq F\ne\R^n.
\]
Indeed if the maximizing $E$ is not contained in the minimizing
$F$, subtraction on $E\cap F$ and $E+F$ gives
$A/a\le B/b$, which implies strict separation for spanning data.
Nonspanning data fail the displayed test by taking $E=F$ to be
the span. The argument also covers $n=1$.

\paragraph{Why two subspaces matter.}
In $\R^3$ put total masses $0.48,0.31,0.21$ on the three pairs
of coordinate normals, split evenly within pairs. Take
$\phi(t)=(2+t)/(1+t)$, so $a=1/2$, $b=1$.
Every individual line and plane satisfies strictly the bounds
$1/2$ and $4/5$ of \cite[(6)--(7)]{Lily}. Yet the first axis
and the plane of the first two axes give
$A\ge0.24>0.21\ge B$. For masses $0.45,0.30,0.25$ the criterion
gives existence and uniqueness. These data exceed both sufficient
line bounds in \cite[Theorems 1.1--1.2]{Lily}.

\subsection{An extension and the geometric input}

On bodies containing the origin in their interiors put
\[
 \capv(K)=\min_{\xi\in\R^n}\int_K e^{\langle \xi,x\rangle}\,dx,
 \qquad \xi_K=\arg\min_{\xi}\int_K e^{\langle \xi,x\rangle}\,dx .
\]
The integrand defines a coercive strictly convex integral in
$\xi$. Its minimizer centers the tilted density. Write
\[
 p_K=(N_K)_\#\left(
  \frac{\langle x,N_K(x)\rangle e^{\langle \xi_K,x\rangle}}
       {n\capv(K)}\,d\mathcal H^{n-1}(x)\right).
\]
This is a probability by the divergence theorem and centering.
It agrees with the preceding definition for symmetric bodies.
The support of $p_K$ is the support of surface area measure, so
it positively spans the space, i.e. is in no closed hemisphere.

\begin{theorem}[Tilted version]\label{tilt}
For data whose support positively spans, without assuming evenness,
Theorem~\ref{range} holds on all bodies containing zero in their
interiors with $|K|$ replaced throughout \eqref{weighted} by
$\capv(K)$ and $p_K$ as just defined.
\end{theorem}
The tilt changes the nonsymmetric inverse problem. In particular
this statement does not characterize ordinary cone-volume data
at an arbitrary choice of origin.

For a positive continuous $h$, let
$[h]=\{x:\langle u,x\rangle\le h(u),\ u\in\ssph\}$.
Our geometric input is the concavity of
\begin{equation}\label{caplog}
       w\longmapsto \log\capv([e^w]).
\end{equation}
For even $w$ this follows from logarithmic Brunn--Minkowski
\cite{OAI}. For general $w$ we use the optimized version in
Liu, Sun and Xiong \cite[Section 3]{LSX}. The passage from
support data to redundant bounds follows by monotonicity.
The corresponding first variation at $w=\log h_K$ in any
continuous direction $f$ is $n\int f\,dp_K$, by the weighted
Aleksandrov variation formula and minimization in $\xi$
\cite[Section 2]{LSX}. Both facts in dimension one can also
be obtained by applying them to a product with a fixed symmetric
interval, since the optimized integrals multiply.
We treat these previously posted results as mathematical inputs.

\paragraph{Other results.}
Section~\ref{forward} gives a converse test for preservation
of log-concavity by integration over slabs. Sections~\ref{heavy}
and \ref{marginals} apply it to inverse powers of convex
potentials and to weighted marginals, in particular Question~19
of \cite{CE}. Sections~\ref{dual} and \ref{pr} return to inverse
problems in the presence of an ambient probability density.

Section~\ref{sing-sec:singular} studies the singular homogeneous
case. Here the rank budget of a subspace must also pay for the
inverse powers whose entire row spaces it contains. The two
appendices give separate rigidity results for Questions~15
and 18 of \cite{CE}.

\section{Rank and splitting}

\begin{lemma}\label{rank}
For every subspace $E$ of dimension $d$ one has
$p_K(E)\le d/n$. Equality for $0<d<n$ forces a splitting of
the normal support across $E$ and a complementary space.
\end{lemma}
\begin{proof}
Put $P_0=\pi_E K$ and $C_z=\{y\in E^\perp:z+y\in K\}$.
Shrink the projection by considering
$K_t=K\cap\pi_E^{-1}(e^{-t}P_0)$ for $t\ge0$.
The function $\log\capv(K_t)$ is concave, since one may impose
the original bounds together with the extra projection bounds,
whose logarithms are affine in $t$. Approximate the indicator
of $E\cap\ssph$ from above by decreasing continuous functions
$f_j$ between zero and one. The bodies $[h_K e^{-t f_j}]$
converge to $K_t$ since every strict contraction about zero of $K_t$
eventually satisfies all the bounds by compactness. The tangent
inequality for \eqref{caplog} therefore gives
\[
       \log\capv(K_t)\le\log\capv(K)-nt\,p_K(E).
\]
Stretching back in $E$ gives a Hausdorff limit
$P_0\times C_0$, since the fibers $C_z$ depend continuously
on $z$ in the interior of $P_0$. This continuity follows from
convexity by sandwiching the fiber at a nearby point between
small enlargements and contractions of the original fiber.
The optimized integral is continuous under such convergence
by inner and outer dilation, and transforms by absolute
determinant under invertible linear maps. Consequently
\[
 \lim_{t\to\infty} e^{dt}\capv(K_t)=\capv(P_0)\capv(C_0)>0.
\]
This proves the bound, and in the equality case
$\capv(P_0)\capv(C_0)\le\capv(K)$.

For the opposite inequality take $\eta=\xi_{C_0}$ and
$F(z)=\int_{C_z} e^{\langle\eta,y\rangle}dy$.
Pr\'ekopa's inequality gives log-concavity. If $v$ is a
supergradient of $\log F$ at zero, test $\capv(K)$ with
$(\xi_{P_0}-v,\eta)$. This gives
$\capv(K)\le F(0)\capv(P_0)$. Hence equality forces
$F(z)=F(0)e^{\langle v,z\rangle}$ on the interior.
Equality in Pr\'ekopa--Leindler for any two interior fibers
then makes them translates by Dubuc's theorem \cite{Dubuc}.
The translates have equal volumes, so the inclusion of their
Minkowski average into the intermediate fiber is equality.
Their centroids vary affinely, and closure yields
$K=\{z+Tz+y:z\in P_0,\ y\in C_0\}$ for a linear map $T$.
The normals are supported on $E$ and the annihilator of the
graph of $T$, as asserted.
\end{proof}

We use a product rule for splittings. Let the normal spaces
$E_i$ form a direct sum, with dimensions $d_i$.
The map $x\mapsto(\pi_{E_i}x)_i$ is invertible. Pull a product
of bodies $K_i\subset E_i$ back by this map. The support function
on each $E_i$ is $h_{K_i}$ and
\begin{equation}\label{product}
   \capv(K)=c_E\prod_i\capv(K_i),\qquad
   p_K=\sum_i(d_i/n)p_{K_i},
\end{equation}
where $c_E$ is the absolute determinant of the inverse map.
These formulas follow by change of variables, or by varying
one factor at a time. In particular no orthogonality is needed.

\section{Proof of the range theorems}

Use the common notation $\capv,p_K$ and restrict all bodies and
variations to be even in the symmetric problem. First normalize
$\capv(K)=1$. The inverse equation for the probability $P$ becomes
\begin{equation}\label{balance}
    g(\log h_K)\,dP=n\lambda\, dp_K .
\end{equation}
Once this holds, multiplying $K$ by
$(n\lambda\,\nu(\ssph))^{1/n}$ gives the required total measure.
By Lemma~\ref{rank}, integrating \eqref{balance} on a subspace
and on the complement of a subspace gives
$A\le\lambda\le B$.

Suppose $A=B$ and $a<b$. For maximizing $E$ and minimizing $F$,
if $k=\dim E-\dim(E\cap F)>0$, then
\[
  Ak/a\le P(E)-P(E\cap F)\le P(E+F)-P(F)\le Bk/b .
\]
This is impossible. Hence $E\subseteq F$, and both are proper
and nonzero. All the inequalities in the mass comparison are
equalities. Thus $p_K(E)=\dim E/n$, $p_K(F)=\dim F/n$,
$g=a$ on the data in $E$ and $g=b$ on those outside $F$,
almost everywhere. Both masses are positive. Lemma~\ref{rank}
proves necessity including the plateau requirements.
For $a=b$, equality forces $p_K=P$ and the same lemma applies.

\subsection{Two variational problems}

Let $\psi(s)=\int_0^s g(r)\,dr$. For a positive finite measure $M$
with positively spanning support in a space of dimension $d$,
define
\[
 J_M(K)=\int\psi(\log h_K)\,dM,\qquad
 A_M=\max_{E\ne0}\frac{aM(E)}{\dim E},\qquad
 B_M=\min_{F\ne\R^d}\frac{b M(S^{d-1}\setminus F)}{d-\dim F}.
\]
\begin{lemma}\label{var}
If $A_M<\lambda<B_M$, there exists a body satisfying
$g(\log h_K)dM=d\,\lambda\,dp_K$ (here $d\,\lambda$ denotes
dimension times the number $\lambda$).
If $g$ is constant, the same assertion holds with
$\lambda=aM(S^{d-1})/d$ under the strict bounds
$M(E)<(\dim E)M(S^{d-1})/d$ on all proper nonzero subspaces.
For $A_M<B_M$ there is also a solution with $\capv(K)=1$
and $\lambda$ determined by the solution.
\end{lemma}
\begin{proof}
For fixed $\lambda$ minimize
\[
                 J_M(K)-\lambda\log\capv(K).
\]
For the constrained problem minimize $J_M$ with $\capv=1$.
In the constant case the first objective is scale invariant,
so impose the same normalization.

Here are compactness details. Take the maximal volume ellipsoid
in $K\cap(-K)$, with successive log semiaxes
$l_1\le\cdots\le l_d$. We have
\begin{equation}\label{approx}
                 \log\capv(K)=\sum_i l_i+O_d(1).
\end{equation}
After mapping the ellipsoid to the unit ball, the lower bound
follows by integrating on the ball. For the upper bound,
John's theorem gives $K\cap(-K)\subset\sqrt d\,B_2^d$ in these
coordinates. By polarity $\operatorname{conv}(K^\circ\cup -K^\circ)$
contains $B_2^d/\sqrt d$. Choose $d$ vectors in $K^\circ$,
each with distance at least $1/\sqrt d$ from the span of its
predecessors by taking a supporting direction orthogonal to that
span. Use their sum as the tilt and enlarge $K$ to the intersection
of their one-sided unit halfspaces. The resulting integral is
at most $e^d d^{d/2}$ by change of variables. This proves
\eqref{approx}.

Consider a sequence with $R=\max_i|l_i|\to\infty$.
After passing to a subsequence take limiting orthonormal axes
and $s_i=\lim l_i/R$. Let $E_i$ be the span of the first $i$
limiting axes. For $u\in E_i\setminus E_{i-1}$ the ellipsoid
lower bound gives $\liminf\log h_K(u)/R\ge s_i$.
Since $\log h_K\ge-R$ everywhere, Fatou gives
\[
 \liminf J_M(K)/R\ \ge\
 \sum_i M(E_i\setminus E_{i-1})
       \big[b(s_i)_+-a(-s_i)_+\big].
\]
Subtract $\lambda\sum s_i$. In the positive part write the
increasing sequence $(s_i)_+$ as a sum of nonnegative multiples
of terminal blocks. Each block $\{k+1,\ldots,d\}$ contributes
$bM(S^{d-1}\setminus E_k)-\lambda(d-k)>0$ per unit coefficient.
In the negative part use initial blocks, with contribution
$\lambda k-aM(E_k)>0$. For the constrained problem choose any
interior $\lambda$, since $\sum s_i=0$. In the constant case
only the whole block has zero cost and $\sum s_i=0$ excludes
a nonzero constant sequence. As $\max|s_i|=1$, the lower
bound after subtraction is strictly positive in every case.

It remains possible that only the outer radius diverges.
When all $l_i$ are bounded, an escaping point has a limiting
direction along a subsequence. A positive mass of normals pairs
with that direction by a fixed positive amount. The integral
$J_M$ then diverges while $\log\capv$ stays bounded.
Consequently sublevel sets of interest have a uniform inner
ball and a uniform outer ball. Blaschke selection and continuity
give a minimizer.

Vary $K$ by $[h_K e^{tf}]$. Its support function is bounded
above by the prescribed data, and $\psi$ is increasing. Hence
using the prescribed data in $J_M$ still gives a minimum at
$t=0$. Differentiate from both sides with \eqref{caplog}.
For fixed $\lambda$ this gives the asserted measure equation.
In the constrained case first divide by the $d$th root of the
new optimized integral. Differentiation gives
$d\,\lambda=\int g(\log h_K)dM$. Even continuous tests suffice
for even measures.
\end{proof}

This proves sufficiency for $A<B$. For uniqueness in the
strictly decreasing case, work in the variables $w=\log h$
with the convex constraint $\log\capv([e^w])\ge0$.
Every normalized solution minimizes $\int\psi(w)dP$ on this
set by the tangent inequality for \eqref{caplog}, followed by
\eqref{balance} and convexity of $\psi$. Strict convexity forces
agreement on $\supp P$ for any two solutions. A body is determined
by its support numbers on the support of its surface area measure.
Indeed intersecting those halfspaces produces a bounded enlargement
with the same first mixed volume against the original body, so
Minkowski's first inequality gives equality of volumes.
Equation \eqref{balance} now fixes the final scale.

\subsection{Building the boundary solutions}

For constant weight, split at any tight proper nonzero subspace
and its support complement. Each restricted measure, divided
by its mass, inherits the classical dimension bounds. A tight
subspace of one factor is tight in the original problem and
splits in that factor by intersecting the given complement with
the factor. Positive spanning descends under a direct split.
Thus by finite recursion Lemma~\ref{var} and \eqref{product}
solve this case. This argument also applies in dimension one.

Let $a<b$, $A=B=\lambda$. Take a maximizing $E$ of largest
dimension and a minimizing $F$ of smallest dimension, so
$E\subseteq F$. Splitting gives a direct decomposition of
the normal space
\[
                E\oplus H\oplus G,\qquad F=E\oplus H,
 \qquad \supp P\subset E\cup H\cup G .
\]
In fact take $G$ to be a support complement to $F$ and $H$
to be the intersection of $F$ with a support complement to $E$.
Let $P_D$ denote restriction to a summand $D$ without
renormalization. On $E$, $aP_E(E)=\lambda\dim E$ and
$aP_E(J)\le\lambda\dim J$. On $G$,
$bP_G(G)=\lambda\dim G$ and
$bP_G(J)\le\lambda\dim J$, the latter by using $F+J$ in
the minimum defining $B$. Tight subspaces of $E$ split by
maximality of their ratio. For a tight $J\subset G$, $F+J$
is a minimizing subspace. Intersect its support complement
with $G$ to obtain a complement to $J$ in $G$. To justify
the dimension here, the support outside $F+J$ lies in $G$
and spans the chosen complement, since the total support spans.
The same reasoning applies to restrictions in the constant case.

Use the constant case on $E,G$ with respective constants $a,b$.
For $H\ne0$, one has
$A_{P_H}<\lambda<B_{P_H}$. Indeed an equality in the upper
mass bound for a nonzero $J\subseteq H$ would enlarge $E$ to
$E+J$ with unchanged maximizing ratio. Equality in the lower
bound for the complement of $J\subsetneq H$ would shrink $F$
to $E+J$ with unchanged minimizing ratio. The weak inequalities
follow from the same comparisons. Apply the fixed multiplier
part of Lemma~\ref{var} to $H$.

Assemble the product using \eqref{product}. Shrink the $E$
body so that $g=a$ on all its normal directions and enlarge
the $G$ body so that $g=b$ on all of its directions.
Both are possible since the endpoint values are attained.
Taking the first scale sufficiently small allows the second
scale to enforce $\capv=1$ exactly. The middle scale stays
fixed. This gives \eqref{balance} and proves both range theorems.

\section{An exact test using bases}\label{forward}

The preceding inverse problem controls how much mass can be
assigned to directions in a subspace. The same restriction has
a forward form. Write $v_1,\ldots,v_m$ for nonzero vectors
spanning $\R^n$. A basis $I$ is a set of $n$ indices with
independent vectors. For $r_i>0$ put
\[
  D(r)=\{x:|\langle v_i,x\rangle|\le r_i,\ 1\le i\le m\}.
\]
\begin{theorem}[Universal rescaling test]\label{basis}
Let $q,r_i$ be positive functions of a variable $z$ in a convex
parameter domain. The following conditions are equivalent.
\begin{enumerate}
\item For every choice of constants $c_i>0$, the function
$z\mapsto q(z)|D((c_i r_i(z))_i)|$ is log-concave.
\item For every basis $I$, the function
$z\mapsto q(z)\prod_{i\in I}r_i(z)$ is log-concave.
\end{enumerate}
The same equivalence holds for one-sided constraints with
positively spanning normals if volume is replaced by $\capv$.
\end{theorem}

\begin{proof}
Put $H(w)=\log |D(e^w)|$ in the symmetric case, with componentwise
exponentials. In the one-sided case take log optimized integral
instead. The function is finite, concave by \eqref{caplog}, and
nondecreasing in each argument. At every $w$ a supergradient
$p$ exists. Its entries are nonnegative and $\sum p_i=n$ by
common scaling. For any index set $J$,
\begin{equation}\label{base}
                \sum_{i\in J}p_i\le\rank\{v_i:i\in J\}.
\end{equation}
Indeed, decreasing those $w_i$ by $t>0$ leaves room for a
symmetric box with radii $c e^{-t}$ in the span of those
normals and $c$ in the orthogonal complement, for fixed small
$c>0$. Its volume lower bounds even the optimized integral.
Compare with the supporting affine upper bound and send
$t\to\infty$.

The vectors satisfying these constraints are convex combinations
of basis indicators. For completeness, sort any real coefficients
in decreasing order. By summation by parts, their scalar product
with $p$ is bounded above by using the rank of each prefix in
place of its cumulative mass. The greedy independent set attains
all those ranks and ends as a basis. Separation proves the claim.
Thus $H$ is an infimum of affine functions with slopes in this
convex hull. After substituting $w_i=\log c_i+\log r_i(z)$
and adding $\log q(z)$, every such function is concave under
condition 2. Taking the infimum preserves concavity.

For necessity fix a basis and let the other constants tend to
infinity. For symmetric slabs the limiting volume is a positive
constant times the product of the basis widths. For one-sided
constraints change variables to the basis coordinates. On the
limiting orthant $x_i\le r_i$, the infimum of the exponential
integrals equals $e^n\prod r_i$, as is seen by optimizing
separately. The optimized integrals converge to this number
apart from the fixed Jacobian. They are bounded above by it
and bounded below by the optimized integrals on boxes
$\prod[-M,r_i]$ for any fixed sufficiently large $M$ once the
other constraints are loose. The one-dimensional minima converge
by compactness of minimizing tilts on a fixed inner interval
and monotone convergence on each fixed box. Take pointwise
limits in the log-concavity inequality.
\end{proof}

The theorem permits positive curvature in some individual log
widths. The cost of this curvature need only be paid on independent
sets of normals. For instance, suppose that some widths form a
group on a subspace of dimension $d$ and each of their logarithms
minus a common nonnegative-curvature function $k$ is concave.
A term $-dk$ in the logarithm of the outside density suffices,
regardless of the number of constraints in the group. The same
argument works for several, possibly overlapping, spans of groups
of indices.

\section{Heavy-tailed factors and a sharp change of variable}
\label{heavy}

Let $A_i:\R^n\to\R^{d_i}$ be surjective linear maps,
$V_i:\R^{d_i}\to(0,\infty)$ finite even convex functions,
and $W$ a finite even convex function. Define
\begin{equation}\label{bd}
       \beta_d=\frac{d+\sqrt{d^2+4d}}2\in(d,d+1).
\end{equation}

\begin{theorem}\label{mainheavy}
For $\beta_i\ge\beta_{d_i}$, the measure
\begin{equation}\label{weight}
 d\mu(x)=e^{-W(x)}\prod_{i=1}^k V_i(A_ix)^{-\beta_i}\,dx
\end{equation}
satisfies the logarithmic Brunn--Minkowski inequality on symmetric
convex bodies. More precisely the function
\[
 (w,b)\ \longmapsto\
 \int_{D(e^w)} e^{-W(x)}
       \prod_i V_i(e^{b_i} A_ix)^{-\beta_i}\,dx
\]
is jointly log-concave. Independent dilations of any finite
number of even log-concave factors are allowed as well.
The spans $\operatorname{im}A_i^\top$ can overlap arbitrarily.
\end{theorem}

For example, the result applies to any product of factors
$(1+|\langle v_i,x\rangle|)^{-\beta_i}$ with
$\beta_i\ge(1+\sqrt5)/2$, even with linearly dependent
directions. The negative logarithm of an individual factor
is concave along a positive ray. This example lies outside
the usual log-concave density setting.

\begin{proof}
First suppose the potentials are maxima of finitely many
affine functions, including their reflections. Include their
minimum at zero as a constant bound. For one factor of rank $d$
write its potential as
$V(y)=\max_j(c_j+|\langle v_j,y\rangle|)$, with the constant
treated separately. Use the layer identity
\[
 V(y)^{-\beta}=\beta\int_{V(y)}^\infty s^{-\beta-1}ds .
\]
Make the change $s=t^{-\rho}$ with $\rho\ge1$.
Up to a constant the new density is $t^{\rho\beta-1}$ on
$0<t<V(0)^{-1/\rho}$. The resulting slab widths in $x$ are
$e^{-b}(t^{-\rho}-c_j)$ with normals $A^\top v_j$.
For any real $c<s$, putting $\alpha=s/(s-c)$ gives
\begin{equation}\label{curve}
 t^2\frac{d^2}{dt^2}\log(t^{-\rho}-c)
   =\rho(1+\rho)\alpha-\rho^2\alpha^2
   \le (1+\rho)^2/4 .
\end{equation}
Each basis uses at most $d$ of these widths. Thus the product
test in Theorem~\ref{basis} holds in this variable provided
\begin{equation}\label{cost}
          \rho\beta-1\ge d(1+\rho)^2/4 .
\end{equation}
Minimizing the required $\beta$ gives
$\rho=\sqrt{1+4/d}$ and \eqref{bd}.

Use a separate variable for each factor. For an exponential
weight $e^{-W}$ use the layer $e^{-s}ds$ on $s>W(0)$,
giving widths $e^{-b}(s-c_j)$ with concave logarithms.
The variables $w,b$ enter all log widths affinely. There
are no mixed second derivatives in any log basis product.
Theorem~\ref{basis} gives joint log-concavity before integrating
in the level variables. Pr\'ekopa's theorem gives the result.
Increasing finite maxima of supporting affine functions, paired
with their reflections, approximate the given potentials.
Dominated convergence on bounded slabs completes the first
assertion about the integrals.

Finally approximate the defining supports of two symmetric
bodies $K,L$ by common finite nested direction sets with dense
union. Use continuity from above to obtain
\begin{equation}\label{logbm}
  \mu([h_K^{1-\lambda}h_L^\lambda])\ge
             \mu(K)^{1-\lambda}\mu(L)^\lambda .
\end{equation}
In particular $\mu(e^t K)$ is log-concave in $t$, the scalar
(B) property.
\end{proof}

\subsection{Optimality within the scalar layer method}

The constant in \eqref{bd} is forced if a single scalar
reparametrization must work before integration for every affine
offset. This distinction matters for $d<\beta<\beta_d$.

\begin{proposition}\label{clock}
Let $\beta>0$. Suppose $s=s(t)$ is a smooth change of variable onto $(0,\infty)$
with nonzero derivative. Assume
\[
     |s'|s^{-\beta-1}(s-c)^d
\]
is log-concave wherever $s>\max(c,0)$, for every real $c$.
Then $\beta\ge\beta_d$.
\end{proposition}
\begin{proof}
Put $z=\log s$, $p(z)=|dz/dt|$ and $l=(\log p)'$ with
derivative in $z$. For a function $F(z)$ the second $t$
derivative divided by $p^2$ is $F''+l F'$.
Applying this to $\log p-\beta z+d\log(e^z-c)$ and taking
the supremum over $\alpha=e^z/(e^z-c)>0$ yields
\begin{equation}\label{ric}
          l'+l^2-\beta l+\tfrac d4(1+l)_+^2\le0 .
\end{equation}
For $0<\beta<\beta_d$, the function
$Q(l)=l^2-\beta l+\tfrac d4(1+l)_+^2$ is strictly positive.
For $l>0$ this follows by minimizing
$l+d(1+l)^2/(4l)$, and for $l\le0$ it is immediate.
The integral of $1/Q$ over the line is finite, whereas
\eqref{ric} forces $\int_0^{l(z)}dr/Q(r)$ to decrease at
speed at least one on the entire real line. This is impossible.
Here and throughout the inverse power exponents are positive.
\end{proof}

The necessity applies also if one begins each level integral
at an arbitrary positive minimum below the tested level and
uses the same change of variable. Taking a rank-$d$ family of
independent equal-offset constraints recovers the scalar test.
We make no claim of failure of \eqref{logbm} below \eqref{bd}.

\section{Power marginals of both signs}\label{marginals}

Let $\mu$ have continuous positive even density nonincreasing
on rays, and satisfy \eqref{logbm}. These assumptions hold for
\eqref{weight}, including $k=0$. The finite-slab form of
\eqref{logbm} follows by monotonicity on redundant data.

\begin{lemma}\label{powerlift}
Let $G$ be positive, continuous and coordinatewise nondecreasing
on the positive orthant, let $\log G(e^w)$ be concave, and
suppose $G(cr)\le c^D G(r)$ for $c\ge1$ and fixed $D>0$.
Then $G^{1/D}$ is concave.
\end{lemma}
\begin{proof}
Every supporting slope of the log function is nonnegative
and has sum at most $D$, by comparing with common negative
increments. Exponentiating the supporting affine functions
after division by $D$ represents $G^{1/D}$ as the infimum
of positive multiples of geometric means with weights summing
to at most one. These are concave by adjoining the constant
coordinate one with the missing weight.
\end{proof}

Applied to $G(r)=\mu(D(r))$, with $D=n$ by the density assumption,
this gives the dimensional Brunn--Minkowski inequality
\begin{equation}\label{DBM}
 \mu((1-\lambda)K+\lambda L)^{1/n}\ge
 (1-\lambda)\mu(K)^{1/n}+\lambda\mu(L)^{1/n}.
\end{equation}
Use a common dense set of normals as in \eqref{logbm}.
Open or unbounded symmetric convex sets of positive measure
follow by inner approximation.

\begin{theorem}[Power marginals]\label{pm}
Let $\Omega\subset\R^m\times\R^n$ be convex with symmetric
sections $\Omega_t$. Assume the integrals below are positive
and finite on the parameter domain in question.
\begin{enumerate}
\item For jointly concave positive functions $\Phi_j$ even in
$x$, and arbitrary real $\gamma_j>0$, the function
\[
  t\longmapsto
  \left(\int_{\Omega_t}\prod_j\Phi_j(t,x)^{\gamma_j}\,d\mu(x)
  \right)^{1/(n+\sum_j\gamma_j)}
\]
is concave.
\item For a jointly convex positive function $\Phi$ even in
$x$, and $\beta>n$, the function
\[
 t\longmapsto
 \left(\int_{\Omega_t}\Phi(t,x)^{-\beta}\,d\mu(x)
 \right)^{-1/(\beta-n)}
\]
is convex. This part requires only \eqref{DBM}.
\end{enumerate}
\end{theorem}
The second assertion with a log-concave even background is
Question~19 in the cited version of \cite{CE}. Lebesgue measure
with $\Omega_t=tK$, $t>0$, and all the functions equal to $t$
shows the sharp powers by scaling.

\begin{proof}
For part 1 use the hypograph variables $y_j>0$ with
$y_j<\Phi_j(t,x)$ and the product measure
$d\mu(x)\prod_j\gamma_j y_j^{\gamma_j-1}dy_j$.
For a finite outer description of a section, consider constraints
\begin{equation}\label{layerslab}
 |\langle v_i,x\rangle|+\sum_j b_{ij}y_j\le h_i,\qquad
 b_{ij}\ge0 .
\end{equation}
Include auxiliary box constraints so all sections are bounded.
Let $G(h)$ be the resulting mass for arbitrary positive $h_i$.
It is positive and nondecreasing. With $h_i=e^{w_i}$ and
$y_j=e^{s_j}$ the remaining slab widths have logarithms
\[
    w_i+\log\left(1-\sum_j b_{ij}e^{s_j-w_i}\right)
\]
jointly concave on the convex domain of positivity.
Zero normals give just domain conditions. The finite-slab
log inequality and monotonicity give a log-concave inner mass.
The remaining layer density is exponential of an affine function
of $s$. Pr\'ekopa's theorem gives log-concavity in $w$.
Direct dilation gives the hypothesis of Lemma~\ref{powerlift}
with $D=n+\sum_j\gamma_j$.

To pass to the original sets, take the closed downward
hypograph in $y$, allowing all negative heights, and intersect
with the positive orthant only when integrating. Its supporting
halfspaces have nonnegative $y$ coefficients. Reflection in $x$
pairs them as in \eqref{layerslab}, with $h_i$ affine in $t$.
One can work separately at two parameter values since
the Minkowski average of their downward hypographs is contained
in the intermediate one. For clarity, truncate $x$ and the
upper heights by boxes first and close each endpoint hypograph.
Each closure is a compact convex set plus the negative $y$
orthant. Its support is continuous on the unit directions
with $b\ge0$. Use the same finite nested dense normals for
both endpoints; the interpolated bounds converge to the support
of their Minkowski average. The positive-volume sections have
positive support in the relevant nonzero directions since they
contain a neighborhood of $(0,0)$ before imposing $y>0$.
Continuity from above, null boundaries, and then increasing the
boxes prove the assertion, including at parameter endpoints.

For part 2 put
\[
 H(t,s)=\mu\{x\in\Omega_t:\Phi(t,x)\le s\}^{1/n}.
\]
It is concave on its positive domain by \eqref{DBM} and convexity
of the epigraph. The layer integrand $F(t,s)=H(t,s)^n s^{-\beta-1}$
satisfies
\[
    F^{-1/(\beta+1-n)}
      =s\left(H/s\right)^{-n/(\beta+1-n)} .
\]
This is convex by the perspective of a convex decreasing function.
The one-dimensional Borell--Brascamp--Lieb inequality
\cite{BL} in $s$ adds one to the reciprocal concavity parameter,
taking $-(\beta+1-n)$ to $-(\beta-n)$. Since
$\beta\int_0^\infty F(t,s)ds$ is the desired integral, the
proof is complete.
\end{proof}

For an even log-concave measure on a proper subspace one may
restrict to its linear support, and truncate or approximate the
potential by finite convex potentials there. More explicitly,
on a fixed bounded set use increasing maxima of affine minorants
of the lower semicontinuous convex potential with a constant
minorant and their reflections, then remove the bounded
truncation. This proves \eqref{logbm} and the preceding
inequalities for such measures, with the smaller support
dimension in place of $n$ whenever positive. The stated ambient
powers follow by composing with concave powers for part 1 and
convex increasing powers for part 2. A mass at zero is immediate.

\paragraph{A converse for a single exponent.}
For each fixed $\beta>n$ the negative-power conclusion for all
such sections and functions is equivalent to \eqref{DBM}.
To see the reverse implication, let $\Omega_t=(1-t)K+tL$ for
$0\le t\le1$ and choose $\Phi$ independent of $x$ and affine
in $t$, with values $\mu(K)^{1/n}$ and $\mu(L)^{1/n}$ at
the endpoints. The marginal in part 2 is now
$\Phi(t)^{\beta/(\beta-n)}\mu(\Omega_t)^{-1/(\beta-n)}$.
Its endpoint chord is exactly $\Phi(t)$, so convexity gives
\eqref{DBM}. In particular the implication used for Question~19
needs no smoothness or spectral estimate beyond the known
dimensional inequality.

\section{A range theorem and a converse for ambient densities}\label{dual}

The subspace argument returns in a second inverse problem.
The weight here is a density on the ambient space, distinct
from the support weight in \eqref{weighted}. All bodies are
origin symmetric in this and the next section. For an even
probability $\mu=f\,dx$ with positive continuous density and
$p\ge0$ use the convention
\[
 S_{\mu,p}(K)=(N_K)_\#\big(
       h_K(N_K)^{1-p}f\,d\mathcal H^{n-1}|_{\partial K}\big),
 \qquad T_p(K)=S_{\mu,p}(K)/\mu(K).
\]
There is no factor $1/n$. Put $U_0(r)=\log r$ and
$U_p(r)=r^p/p$ for $p>0$. For $0<\lambda<1$ define
\[
 M_p(K,L)=[U_p^{-1}((1-\lambda)U_p(h_K)+\lambda U_p(h_L))].
\]

For $p=0$ impose two additional assumptions.
\begin{enumerate}
\item The density is a positive mixture
$f(x)=\int\ind_C(x)\,d\tau(C)$ of indicators of symmetric convex
bodies, with positive mixing mass on bodies contained in any
given ball about zero.
\item Densities of orthogonal projections of $\mu$ are uniformly
bounded over nonzero subspaces, including the full space.
\end{enumerate}
These hold for every positive continuous even quasi-concave
probability density with unique maximum at zero. Indeed use
its closed superlevel sets, which are bounded at positive levels
by integrability and convexity. Levels near the maximum give
arbitrarily small bodies. Above a fixed intermediate level the
bodies are uniformly bounded. Below it they contain a fixed ball.
For these latter bodies, the volume of any fiber over a $d$-space
is bounded by a constant times the full volume. To see this,
take the half-sum of that fiber and a $d$-ball in the fixed
ball, parallel to the projection space. Integration over levels
proves the projection bound. Finite mixtures of such densities
also qualify, even when their superlevel sets are no longer convex.

\begin{theorem}[Range and uniqueness]\label{equiv}
Under the preceding assumptions the range of $T_p$ consists
of all even finite positive spanning measures $\sigma$ subject
only, when $p=0$, to
\begin{equation}\label{strictsub}
       \sigma(E)<\dim E\qquad(0\ne E\subseteq\R^n).
\end{equation}
For each $p$ the following are equivalent.
\begin{enumerate}
\item $T_p$ is injective.
\item For every $K\ne L$,
\begin{equation}\label{tangentgeneral}
 \log\mu(L)<\log\mu(K)+
       \int (U_p(h_L)-U_p(h_K))\,dT_p(K).
\end{equation}
\item $\mu(M_p(K,L))>\mu(K)^{1-\lambda}\mu(L)^\lambda$
for every $K\ne L$ and every $0<\lambda<1$.
\end{enumerate}
In this case $T_p$ is a homeomorphism onto the indicated range
in the Hausdorff and weak topologies. Injectivity on polytopes
alone implies the non-strict version of statement 3 for all bodies.
\end{theorem}

Thus the image is fixed throughout a class containing every
probability proportional to $V^{-\beta}$ for $V$ positive, even
and strictly convex and $\beta>n$. Within this class, strict
logarithmic Brunn--Minkowski is precisely a uniqueness question.

\begin{proof}
Every image spans by positivity of the density. For $p=0$,
at each common regular point of $\partial K$ and
$\partial(K\cap C)$ the outer normals agree. Consequently
\[
 S_{\mu,0}(K)(E)
 \le n\int |K\cap C|\,p_{K\cap C}(E)\,d\tau(C)
 \le (\dim E)\mu(K)
\]
by Fubini and the symmetric rank bound \cite{BLYZ}, also
proved in Lemma~\ref{rank}. The first upper estimate can
omit all $C\subset\operatorname{int}K$ since they contribute
nothing to the left side. This gives strictness in the final
bound for every nonzero $E$.

For prescribed data in the proposed range minimize
\begin{equation}\label{free}
    \mathcal F_\sigma(K)=\int U_p(h_K)\,d\sigma-\log\mu(K).
\end{equation}
For $p>0$ the two terms are nonnegative. Spanning bounds the
outer radius on sublevels, and a positive lower bound on mass
bounds the inradius from below by absolute continuity and
compactness of directions. For $p=0$ take a John ellipsoid of
$K$ with ordered log semiaxes $l_1\le\cdots\le l_n$. Projecting
onto the span of the axes with negative logs gives
\[
       -\log\mu(K)\ge\sum_i(-l_i)_+-O(1).
\]
If $R=\max|l_i|\to\infty$, pass to limiting axes with initial
spans $E_i$ and put $s_i=\lim l_i/R$. The same lower bound as
in Lemma~\ref{var} gives
\[
 \liminf\mathcal F_\sigma(K)/R\ge
    \sum_i s_i\sigma(E_i\setminus E_{i-1})+\sum_i(-s_i)_+ .
\]
This is strictly positive. Each negative initial block of length
$i$ costs $i-\sigma(E_i)$ per unit and each positive terminal
block costs $\sigma(\ssph\setminus E_{i-1})$ if it starts at $i$.
Compactness proves attainment in both cases.

Use continuous even perturbations of $U_p(h_K)$ as prescribed
data, applying $U_p^{-1}$ before forming the body. The objective
using the prescribed data is at least the objective using the
actual supports, with equality at zero. Weighted Aleksandrov
variation \cite{LLT} gives derivative $\int z\,dT_p(K)$ for
the log mass in direction $z$, since $(U_p^{-1})'=h_K^{1-p}$
at the corresponding argument. Thus every minimizer has
$T_p(K)=\sigma$, proving surjectivity.

Here is a direct justification of the variation for continuous
densities. At radial direction $v$ the radius is the minimum
of $h(u)/\langle u,v\rangle$ over positive denominators.
For $h=h_K$, almost every $v$ has a unique minimizer, the
normal at the radial point. For small perturbations all
minimizing denominators are uniformly bounded away from zero,
by inner and outer ball bounds. Differentiating the minimum
at a unique minimizer gives logarithmic radius derivative
$z(u)h_K(u)^{-p}$. The difference quotients are bounded,
so differentiation in polar coordinates followed by radial
projection gives exactly the formula above.

Now suppose $T_p$ is injective. For $\sigma=T_p(K)$ the
unique minimizer must be $K$, giving \eqref{tangentgeneral}.
Apply that inequality at $M_p(K,L)$ to both endpoints, taking
equality if an endpoint equals the intermediate body. The
weighted sum of the two increments integrates to zero. Indeed
the imposed support bound is attained in the normal direction
at every regular boundary point of the intermediate body.
Some constraint is active by compactness, and the supporting
normal is unique there. This gives statement 3. Conversely,
the log mass of the prescribed interpolating data is concave
in $\lambda$ by monotonicity and statement 3, and strictly
above its endpoint chord for $K\ne L$. Its derivative at
zero gives \eqref{tangentgeneral}. Adding the two strict
tangent inequalities in opposite orders precludes equal images.
For polytopes, finite support of the prescribed data forces
every minimizing body to be a polytope by reconstruction from
surface area support. Thus under polytopal injectivity we obtain \eqref{tangentgeneral} for every
polytopal $K$ and arbitrary $L$ by minimization. Approximate
$K$ by polytopes and pass to the non-strict inequality before
applying it at the intermediate body.

For clarity, $T_p$ is weakly continuous by weak continuity of
surface area and normal-position measures of convex bodies,
or by radial parametrization. In the latter proof the radial
functions converge uniformly, the normals converge almost
everywhere by uniqueness at regular points of the limit,
and $\langle x,N_K\rangle\,d\mathcal H^{n-1}$ pulls back to
the $n$th power of the radial function times spherical measure.
Compactness of the minimizing bodies above is uniform for
$\sigma_j\to\sigma$ in the range. Indeed for $p=0$ the lower
bound from the ellipsoid still holds for $u_j\to u$ in place
of a fixed $u$, since the relevant limiting axial component
is nonzero. Apply Fatou after coupling the normalized data to
converge almost surely, with total masses converging separately.
For $p>0$ the uniform outer bound follows from the limiting
spanning condition. Comparison with a fixed ball and uniqueness
therefore give continuity of the inverse.
\end{proof}

\paragraph{Arbitrarily many preimages.}
Let $\gamma$ be standard Gaussian, $Q=[-1,1]^n$ and
$G(r)=\gamma(rQ)$. Mix equal weights of $k$ centered spherical
Gaussians with standard deviations $1,R,\ldots,R^{k-1}$. On
$rQ$, $T_0$ is uniform on the coordinate pairs with total
\[
 b_R(r)=\frac{\sum_{j=0}^{k-1}(r/R^j)G'(r/R^j)}
                   {\sum_{j=0}^{k-1}G(r/R^j)} .
\]
At $r=R^i$ this tends to $G'(1)/(i+G(1))>0$ for $0\le i<k$.
At $r=R^{i+1/2}$ it tends to zero for the same indices.
Choose a positive level below all the first limits. For large
$R$ there are at least $2k-1$ distinct cubes at this level.
The density is smooth and strictly decreasing radially. The
rank criterion alone therefore gives no bound on multiplicity.

\section{The complete family at fixed background mass}\label{pr}

Return to the density in Theorem~\ref{mainheavy}. Normalize
\eqref{weight} to a probability $\mu=f\,dx$ and assume that
either $W$ is strictly convex, or some $V_i$ is strictly
convex with $d_i=n$. No differentiability is required.
Examples include a nondegenerate Gaussian and the probability
proportional to $(1+\sqrt{1+|Tx|^2})^{-\beta}$ for $T$ invertible
and $\beta\ge\beta_n$. In both cases the other factors in
Theorem~\ref{mainheavy} are allowed. The layer representation
in that theorem is a mixture as in Section~\ref{dual}, since
the strictly convex factor alone provides arbitrarily small
level sets. The projection bounds also hold, as detailed below.

Fix an even spanning probability $P$ on the sphere and set
$J_p(t)=U_p(e^t)$. For $s<0$ put
\begin{equation}\label{profile}
 H_p(s)=\inf_{\log\mu(K)\ge s}\int J_p(\log h_K)\,dP .
\end{equation}
For comparison, Langharst, Liu and Tang \cite[Theorem 1.4]{LLT}
give a prescribed-mass existence theorem for rotationally invariant
weights, with a strict subspace condition for $p=0$. We use
strict logarithmic interpolation to handle every spanning $P$,
establish uniqueness, and recover the unnormalized problem.

\begin{theorem}[A scalar description of all solutions]\label{profilethm}
The function $H_p$ is strictly increasing, strictly convex and $C^1$.
For each $s<0$ the unique minimizer $K_s$ has $\mu(K_s)=e^s$.
The complete list of solutions of $S_{\mu,p}(K)=mP$, $m>0$,
consists of the $K_s$ with
\begin{equation}\label{scalar}
                m=m_p(s):=e^s/H_p'(s).
\end{equation}
In particular the following statements hold.
\begin{enumerate}
\item For $0\le p<n$, the maximum $m_*=\max_{s<0}m_p(s)$ exists.
There are at least two solutions for $0<m<m_*$, at least one
for $m=m_*$, and none above.
\item For $p>n$ every $m>0$ gives a unique solution.
For $p=n$ there is exactly one if
\[
    0<m<\frac{n f(0)}{\displaystyle\inf_{|K|=1}\int h_K^n\,dP},
\]
and none otherwise.
\item The limits of $H_p'(s)$ as $s\to-\infty$ are zero
for $p>0$ and $\max_{E\ne0}P(E)/\dim E$ for $p=0$.
In particular $T_p$ is a homeomorphism onto the range in
Theorem~\ref{equiv}.
\end{enumerate}
\end{theorem}

\begin{proof}
First we establish strictness of \eqref{logbm} for distinct
bodies and $0<\lambda<1$. We use an elementary perturbation.
For a finite strictly convex function $U$ on $\R^n$ and a
continuous compactly supported $a$, let $U_\eps$ be the lower
convex envelope of $U+\eps a$. Then
\[
  |U_\eps-U|\le|\eps|\|a\|_\infty,\qquad
  U_\eps(x)=U(x)+\eps a(x)+o_x(|\eps|).
\]
Indeed, fix $x$ and a supporting affine function $\ell$ there.
The gap $U-\ell$ is bounded below away from zero outside
each ball about $x$, by strict convexity on the sphere and
convexity along rays. For any $\delta>0$ the function
$\ell+\eps a(x)-|\eps|\delta$ is therefore a minorant for
small $|\eps|$, by continuity near $x$ and boundedness elsewhere.
This proves the expansion. Evenness is preserved for even data.

Given an even continuous compactly supported $g$, apply this
perturbation to $W$ with $a=g$ in the first case. In the
second case use $U=V_i$ and $a(y)=V_i(y)g(A_i^{-1}y)/\beta_i$.
The perturbed potential stays positive in the second case.
The density, up to normalization, has derivative $-gf$ at
zero from both sides, with bounded difference quotients on
compact sets. Theorem~\ref{mainheavy} applies throughout.
If equality held, the derivative of the logarithmic deficit
at zero would vanish,
giving for $M=[h_K^{1-\lambda}h_L^\lambda]$
\[
 \frac{\ind_M}{\mu(M)}
   =(1-\lambda)\frac{\ind_K}{\mu(K)}
                 +\lambda\frac{\ind_L}{\mu(L)}
                 \quad\text{a.e.}
\]
Even tests suffice since the densities are even. The common
interior contains a ball, so the value there exceeds the value
on any part of the symmetric difference. This forces $K=L$.

We record two bounds on $f$. It has maximum $f(0)$ and is bounded
by $C(1+|x|)^{-n-\delta}$ for some $\delta>0$. Indeed the
strict factor grows at least linearly in its potential outside
a ball, by convexity and strict increase on every ray, uniformly
by compactness. In particular the densities of all orthogonal
projections are uniformly bounded, including in dimension one.

\paragraph{Minimization and differentiation.}
A lower bound on mass bounds the inradius from below by the
one-dimensional projection estimate. With this lower bound an
upper bound on the objective bounds the circumradius. Indeed
an escaping sequence of points has a limiting direction, and a
positive mass of normals pairs uniformly positively with it.
Compactness gives a minimizer. Scaling down gives equality in
the mass constraint and strict increase of $H_p$. Interpolate
any two different minimizers logarithmically. The strict mass
surplus allows a strict contraction of the interpolant, while
convexity and monotonicity of $J_p$ bound its objective by the
corresponding arithmetic average. This proves uniqueness at
fixed mass and strict convexity in $s$.

For any subgradient $\alpha$ of $H_p$ at $s$ and continuous even
$z$, put $h=h_{K_s}$. Then
\[
 \int J_p(\log h+tz)\,dP\ge H_p(\log\mu([h e^{tz}]))
 \ge H_p(s)+\alpha\big(\log\mu([h e^{tz}])-s\big).
\]
There is equality at zero. The weighted first variation
\cite{LLT} gives $h^p dP=\alpha e^{-s}dS_{\mu,0}(K_s)$.
Thus the subgradient is uniquely specified and positive, proving
$C^1$ regularity and \eqref{scalar}. Conversely, for $K\ne L$
the tangent inequality for the strict interpolation reads
\begin{equation}\label{stangent}
 \log\frac{\mu(L)}{\mu(K)}
   <\int\log(h_L/h_K)\,\frac{dS_{\mu,0}(K)}{\mu(K)} .
\end{equation}
If $K$ solves the equation and $\mu(L)\ge\mu(K)$, convexity
of $J_p$ implies that $L$ costs strictly more. This proves
exhaustiveness. Nonspanning data are impossible by positivity
of the density on the boundary.

\paragraph{The endpoints.}
As $s\uparrow0$ the inradius tends to infinity by full support
and compactness of the sphere. Hence $H_p(s),H_p'(s)\to\infty$.
Since $\mu(cK)\le c^n\mu(K)$ for $c\ge1$,
$S_{\mu,0}(K)(\ssph)\le n\mu(K)$. Consequently
\[
 H_p'(s)\ge n^{-1}\int h_{K_s}^p\,dP\ge c_P e^{ps/n}.
\]
The second bound follows by taking a point of maximal radius,
using $\min_{|v|=1}\int|\langle v,u\rangle|^p dP(u)>0$
for $p>0$, and bounding the mass of a ball by $f(0)$ times
its volume. For $p=0$ the integral is one. Hence $m_p$ tends
to zero at both ends when $p<n$, proving part 1 by continuity.

For $p>0$ let $F(v)=H_p(\log v)$, $0<v<1$. As $v\downarrow0$,
\begin{equation}\label{smallmass}
 F(v)\sim (v/f(0))^{p/n}\inf_{|K|=1}p^{-1}\int h_K^p\,dP .
\end{equation}
The lower bound follows from $f\le f(0)$ and homogeneity.
For the upper bound shrink any fixed unit-volume body to mass
$v$ and then take the infimum. The constant is positive by the
same radius estimate. In particular $H_p'(-\infty)=0$ for
$p>0$.

For $p\ge n$ exponentiate \eqref{stangent} and use the weighted
arithmetic-geometric mean inequality for $(h_L/h_K)^p$ with
weights $dS_{\mu,0}(K)/(p\mu(K))$, assigning the remaining
weight to one. This yields
\[
       \mu(L)-\mu(K)<\frac1p\int(h_L^p-h_K^p)\,dS_{\mu,p}(K).
\]
Applied to the two minimizers this is the strict supporting
line inequality for $F$, with $F'(v)=1/m_p(\log v)$.
Thus $F'$ increases strictly from the slope at zero given
by \eqref{smallmass} to infinity, proving part 2.

\paragraph{The limiting rank.}
Strict logarithmic interpolation implies statement 3 of
Theorem~\ref{equiv} for every $p\ge0$ by the scalar power
mean inequality. This gives the homeomorphism. For $p=0$ the
range of $T_0$ on the ray through $P$ is precisely
$\{aP:0<a<1/D\}$, $D=\max_{E\ne0}P(E)/\dim E$.
By \eqref{scalar} the coefficients are exactly $1/H_0'(s)$,
strictly decreasing in $s$. This proves part 3.
\end{proof}

The threshold in part 1 is variational. The theorem does not
assume that $m_p$ has a single maximum. For the standard Gaussian
and rotation-invariant $P$, uniqueness at fixed mass forces
balls. At radius $r$ the total is
$|\ssph|(2\pi)^{-n/2}r^{n-p}e^{-r^2/2}$, so for $p<n$
the critical radius is $\sqrt{n-p}$.

\section{An inverse theorem for products of singular weights}
\label{sing-sec:singular}

In Section~\ref{forward}, rank bounds controlled the effect of
rescaling slabs. We now reverse the question for singular weights.
Throughout this section the bodies are origin-symmetric.

Write $h_K$ and $\rho_K$ for the support and radial functions
of $K$ and $N_K$ for its almost everywhere defined outer unit
normal. If $w$ is even, nonnegative, locally integrable and
homogeneous of degree $q-n$, $q>0$, set
\begin{equation}\label{sing-normal}
 \M_w(K)=\int_K w(x)\,dx,\qquad
 \C_w(K)=(N_K)_\#\big(\langle x,N_K(x)\rangle w(x)
                     \,d\HH^{n-1}|_{\partial K}\big).
\end{equation}
The total mass of $\C_w$ is $q\M_w(K)$ by radial integration.
Write $\sigma(E)=\sigma(E\cap\Sph)$ for subspaces of the normal
space. When $w(x)=|x|^{q-n}$, $\C_w=n\widetilde C_q$ in the
convention of Huang, Lutwak, Yang and Zhang \cite{HLYZ}. In
particular, we use the unit sphere with its usual area measure
and no probability normalization in $\widetilde C_q$.

We record the variation for this class. For a positive
continuous function $h$ on the sphere set
$[h]=\{x:\langle u,x\rangle\le h(u)\ \text{for all }u\}$.
If $K_t=[h_K e^{t z}]$ for continuous even $z$, then
\begin{equation}\label{sing-var}
    \left.\frac{d}{dt}\right|_{0}\M_w(K_t)
                      =\int z\,d\C_w(K).
\end{equation}
Indeed, for almost every radial direction $v$ the minimum of
$h_K(u)/\langle u,v\rangle$ over positive denominators has
unique minimizer $N_K(\rho_K(v)v)$. Taking the first derivative
of the log minimum gives $z$ there. The difference quotients
are bounded by $\|z\|_\infty$, and
$\M_w(K)=q^{-1}\int_{\Sph}\rho_K^q w\,dv$.
Dominated convergence proves \eqref{sing-var}, also for locally
integrable singular homogeneous weights.

Let $A_i:\R^n\to\R^{d_i}$ be surjections, $1\le i\le l$,
let $\|\cdot\|_i$ be arbitrary norms, and let
$U_i=\operatorname{im}A_i^\top$ in the normal space.
For $\alpha_i>0$ assume
\begin{equation}\label{sing-integrable}
       \sum_{i\in I}\alpha_i<\dim\sum_{i\in I} U_i
           \qquad(\varnothing\ne I\subseteq\{1,\ldots,l\}).
\end{equation}
Consider
\begin{equation}\label{sing-prod}
 w(x)=\prod_i\|A_i x\|_i^{-\alpha_i},\quad
 q=n-\sum_i\alpha_i,\quad
 a(E)=\sum_{i:U_i\subseteq E}\alpha_i .
\end{equation}
We include the empty product. Condition \eqref{sing-integrable}
is exactly local integrability. Necessity follows by radial
integration transverse to the common kernel of the maps in
$I$, bounding the other factors below on a ball. Sufficiency
is proved below.

For an even measure $\sigma$ of mass $q$ we prescribe
$\C_w(K)/\M_w(K)=\sigma$. This normalization removes the
common scale. For a prescribed unnormalized measure $\nu$
use $\sigma=q\nu/\nu(\Sph)$ and then impose
$\M_w(K)=\nu(\Sph)/q$ by dilation.

\begin{theorem}[Ranks with prescribed subspaces]\label{sing-th:inverse}
An even positive measure $\sigma$ of mass $q$ occurs if and only
if its support spans $\R^n$, for every subspace $E$ one has
\begin{equation}\label{sing-rank}
                    \sigma(E)+a(E)\le\dim E ,
\end{equation}
and for each tight proper nonzero $E$ there is a complement $F$
such that
\begin{equation}\label{sing-split}
 \supp\sigma\subset E\cup F,\qquad
 \text{each $U_i$ is contained in $E$ or in $F$.}
\end{equation}
With strict inequalities on all proper nonzero subspaces, the
body is unique up to scale. In general all solutions come from
one by independent dilations in a direct product decomposition
respecting \eqref{sing-split}. After decomposing to factors with
strict inequalities, the scale of each factor is free for
normalized data. For fixed unnormalized data one scalar product
constraint remains.
\end{theorem}

For example, $w(x)=\|x\|_Q^{q-n}$ with $0<q<n$ and any symmetric
convex unit ball $Q$ gives for spanning data exactly $\sigma(E)<\dim E$ on proper
nonzero subspaces, and uniqueness up to scale. Thus the usual
condition on spanning probability data is $P(E)<\dim E/q$.
For the Euclidean ball see \cite{BLYZZ,XY,Hy}, and for existence
with more general star bodies see \cite{LLLi}. Convexity of $Q$
matters in our proof of uniqueness.
As an example with several maps, on $\R^3$ take row spaces
$\langle e_1,e_2\rangle$ and $\langle e_2,e_3\rangle$, both
with exponent one. Their intersection prevents assignment to
separate summands, and together they span. Thus no proper
nonzero equality is admissible and every spanning even measure
of mass one gives a unique normalized shape.

\subsection{Basis estimates and compactness}\label{sing-sec:flag}

We give details of the rank argument because summing the
exponents of all factors that merely intersect $E$ would give
the wrong criterion. Work with an ellipsoid with orthonormal
axes $v_j$ and log semiaxes $l_j$, and an enclosing box with
these axes and half-widths $\sqrt n\,e^{l_j}$. Layer integration
of \eqref{sing-prod} uses variables $b_i\in\R$ and constraints
$\|A_i x\|_i\le e^{b_i}$ with density
$\prod_i\alpha_i e^{-\alpha_i b_i}db_i$.

Take a fixed limiting frame of axes and include its $n$ vectors
together with all the rows of the $A_i$ in a list of normals.
Assign costs $l_j$ to the axes and $b_i$ to every row from map
$i$. Write
\[
  \Psi(l,b)=\min_{\text{bases }B}\sum_{v\in B}\operatorname{cost}(v)
                                  -\sum_i\alpha_i b_i .
\]
Each limiting basis remains independent in a neighborhood of
this frame with determinant bounded away from zero. Keeping
only its slabs gives an upper bound $C\exp(\Psi(l,b))$ for
the volume of the intersection times the layer density.
Here norm comparison absorbs the fixed row constants. This is
the independent-basis estimate of Section~\ref{forward}, used before
integrating the levels.

Let $F_t$ be the span of all normals of cost at most $t$ in
the limiting list, $D_t$ the span of the axes with $l_j\le t$,
and $I_t=\{i:b_i\le t\}$. If $\sigma$ has mass $q$ and
$l(u)$ is the largest $l_j$ on a nonzero component of $u$ in
the limiting frame, the greedy basis algorithm gives
\begin{equation}\label{sing-flag}
  \int l(u)\,d\sigma(u)-\Psi(l,b)
    =\int_{\R}\left[\dim F_t-\sigma(D_t)
                       -\sum_{i\in I_t}\alpha_i\right]dt .
\end{equation}
Indeed, insert vectors in increasing cost order and retain
independent ones. Exactly $\dim F_t$ have been retained through
level $t$. Integrating the differences of cumulative counts
gives the identity since both totals before subtracting are $n$.
In particular $\Psi(0,b)<0$ for $b\ne0$. For negative $t$ use
\eqref{sing-integrable}, and for nonnegative $t$ the integrand is
the sum of omitted exponents. By homogeneity and compactness
$\Psi(0,b)\le-c|b|$. This proves local integrability and gives
for a body in the enclosing box, $R=\max |l_j|$,
\begin{equation}\label{sing-ell}
   \log\M_w(K)\le \sup_b\Psi(l,b)+O(1+\log(1+R)).
\end{equation}
Indeed $\Psi(l,b)\le nR-c|b|$ and $\Psi(l,0)\ge-nR$.
Integrate inside a ball of radius $C(1+R)$ using the supremum
and outside using exponential decay relative to $e^{-nR}$.
When there are no maps just use the box bound.

Suppose now that \eqref{sing-rank} is strict on proper nonzero
subspaces. Minimize
\begin{equation}\label{sing-energy}
      \int\log h_K\,d\sigma-\log\M_w(K).
\end{equation}
Scale each body so its John ellipsoid has largest log semiaxis
zero. John's theorem gives the enclosing box used above. Along
a degenerating sequence pass to a limiting frame and
$l_j/R\to s_j$, with $\min s_j=-1$, $\max s_j=0$.
The inner ellipsoid gives
$\liminf\log h_K(u)/R\ge s(u)$, using the notation in
\eqref{sing-flag}. Since all ratios are at least $-1$, Fatou and
\eqref{sing-ell} bound the liminf of \eqref{sing-energy} divided by $R$
below by
\[
         \int s(u)\,d\sigma-\max_b\Psi(s,b).
\]
Here the maximum is attained by the decay above and depends
continuously on the axis costs, also directly by the uniform
$n$-Lipschitz bound in the maximum norm.

This difference is positive. In \eqref{sing-flag}, $D_t\subseteq F_t$
and $U_i\subseteq F_t$ for $i\in I_t$, so all integrands are
nonnegative by \eqref{sing-rank}. For $-1<t<0$, $D_t$ is proper
and nonzero. If $F_t$ is proper, strictness applies. If $F_t$
is the whole space, $\sigma(D_t)<q$ by the spanning hypothesis.
Compactness and continuity then yield a minimizer.
Varying as in \eqref{sing-var}, using the prescribed upper supports
in the increasing first term of \eqref{sing-energy}, gives exactly
$\C_w(K)=\M_w(K)\sigma$.

\subsection{Logarithmic interpolation and the equality mechanism}

Write $K_\lambda=[h_K^{1-\lambda}h_L^\lambda]$.
We use the logarithmic Brunn--Minkowski inequality for volume
\cite{OAI} and, for the classification of equality in this
subsection, the direct-sum conclusion in \cite[Theorem 1.1]{LSX}.
We take those preprint results as inputs. Dimension one follows
directly from intervals.

\begin{lemma}\label{sing-log}
For \eqref{sing-prod}, $\M_w(K_\lambda)\ge
\M_w(K)^{1-\lambda}\M_w(L)^\lambda$. Equality at an interior
parameter holds precisely for products with independent dilations
in complementary primal subspaces, where each $A_i$ vanishes on
all but one summand. Summands with identical dilation may be
combined.
\end{lemma}

\begin{proof}
Put $C(b)=\bigcap_i\{x:\|A_i x\|_i\le e^{b_i}\}$ and
$F_K(b)=e^{-\sum_i\alpha_i b_i}|K\cap C(b)|$.
The volume inequality and inclusion of the interpolated
intersection give
\[
 F_{K_\lambda}((1-\lambda)b+\lambda b')
                   \ge F_K(b)^{1-\lambda} F_L(b')^\lambda.
\]
Indeed each norm bound is an intersection of slab bounds whose
right sides scale by $e^{b_i}$. The functions are positive
continuous, integrable by \eqref{sing-ell}, and log-concave by the same
argument with equal bodies. Apply Pr\'ekopa--Leindler in $b$.
This also gives concavity of
$z\mapsto\log\M_w([e^z])$ for even continuous $z$, by monotonicity.

In the equality case Dubuc's theorem \cite{Dubuc} gives $c\in\R^l$
and a positive constant $a$ with
$F_L(b+c)=aF_K(b)$ and $F_{K_\lambda}(b+\lambda c)=a^\lambda F_K(b)$
everywhere. Sending all the levels to infinity after cancelling
the exponential factors yields equality for ordinary volume.
Sending all but the $i$th level to infinity and dividing by
the volumes shows that, for $X,Y,Z$ uniform in $K,L,K_\lambda$,
respectively,
\begin{equation}\label{sing-distrib}
 \|A_i X\|_i\ \stackrel{\rm law}=\ e^{-c_i}\|A_iY\|_i\
          \stackrel{\rm law}=\ e^{-\lambda c_i}\|A_i Z\|_i .
\end{equation}
For an empty product use just ordinary volume equality.

By \cite{LSX}, $K=\bigoplus K_j$, $L=\bigoplus r_j K_j$
in complementary subspaces. The factors are symmetric by
projection. The intermediate body is $\bigoplus r_j^\lambda K_j$.
For this identity use H\"older on the sum of the factor supports
in one direction and the constraints restricted to each dual
summand in the other. Write $X=\sum X_j$ with independent uniform
factors. For a fixed $i$ the function
\[
          H(t)=\E\Big\|\sum_j t_j A_i X_j\Big\|_i
\]
is convex and nondecreasing in each nonnegative coordinate by
symmetry. In a coordinate with $A_i X_j$ nonzero with positive
probability it is strictly increasing on $[0,\infty)$.
Indeed conditional on all other terms through their sum $Y'$,
the conditional expectation is even convex in $t_j$. At $Y'=0$
the increase between any two fixed distinct nonnegative values
is strict, and remains strict near zero, an event of positive
probability. By \eqref{sing-distrib}, $H$ has the same value at
$\mathbf1$, $t=(r_j e^{-c_i})_j$, and $t^\lambda$. The coordinatewise
arithmetic-geometric mean inequality followed by convexity
forces $t_j=1$ on every active coordinate. Grouping by $r_j$
gives the assertion. Conversely, in the stated decomposition
the integral factors up to a fixed Jacobian and hence equality
holds by separate homogeneity.
\end{proof}

\subsection{Necessity, splitting and reconstruction}

Let $\sigma=\C_w(K)/\M_w(K)$. It spans since the weight is
positive and finite almost everywhere on the boundary by radial
projection, so its normal support is that of surface area measure.
By \eqref{sing-var} and Lemma~\ref{sing-log} the tangent inequality is
\begin{equation}\label{sing-tan}
   \log\M_w(L)-\log\M_w(K)\le
                      \int\log(h_L/h_K)\,d\sigma.
\end{equation}
This shows that every solution minimizes \eqref{sing-energy}, and two
solutions give equality in logarithmic interpolation by applying
\eqref{sing-tan} in both directions.

For a $k$-space $E$ consider
$K_t=K\cap\{x:\pi_E x\in e^{-t}\pi_E K\}$ for $t\ge0$.
The logarithm of its mass is concave in $t$ by the interpolation
inclusion, keeping the original constraints as well as the
shrinking projection constraints. Since $h_{K_t}=e^{-t}h_K$
on $E$ and $h_{K_t}\le h_K$ elsewhere, \eqref{sing-tan} gives
\[
   -(k-a(E))t-O(1)\le \log\M_w(K_t)
                      \le\log\M_w(K)-t\sigma(E).
\]
For the lower bound insert a small fixed product of balls
contracted by $e^{-t}$ along $E$ only. The factors with
$U_i\subseteq E$ gain exactly $e^{\alpha_i t}$ and all other
factors are bounded below. This proves \eqref{sing-rank}.

In case of equality the concave function
$\log\M_w(K_t)+t\sigma(E)$ is constant, since it is bounded
below and has its maximum at zero. Thus $K,K_t$ give equality
in Lemma~\ref{sing-log} for $t>0$. Also
$h_{K_t}=h_K$ at $\sigma$-almost every normal outside $E$,
by equality in the upper bound. In the product given by the
lemma each normal summand is spanned by the support of the
component measure there. On a summand whose scale is different
from one, all that support must therefore be in $E$, and the
scale must equal $e^{-t}$. Conversely any $u\in E$ can have no
component in a scale-one summand, since this would give
$h_{K_t}(u)>e^{-t}h_K(u)$ by additivity of support functions
in dual coordinates. Thus the changed summands span exactly
$E$ in the normal space. The others supply $F$ in \eqref{sing-split}.
In particular the body itself splits at each tight subspace.

For the converse, split at a tight proper $E$ with complement
$F$ as in \eqref{sing-split}. The coordinates
$x\mapsto(\pi_E x,\pi_F x)$ are invertible even if the
summands are not orthogonal. Every factor depends only on one
coordinate. The restriction $\sigma|_E$ has the necessary mass
$\dim E-a(E)$, and likewise on $F$. Both restrictions span
and inherit \eqref{sing-rank}. A tight subspace $J$ of one summand
is tight globally. A global complement respecting \eqref{sing-split}
intersects the summand in a complement to $J$ there, by the
direct-sum dimension formula since $J$ lies in that summand.
It still respects all restricted data and row spaces.

Recursion ends in strict problems solved in Section~\ref{sing-sec:flag}.
Pull the product back in the indicated coordinates. The integral
is a constant times the product of the factor integrals.
Its log variation is the sum of the factor variations supported
on the corresponding normal spaces, either by boundary
integration or by varying the factors separately. Thus it gives
the required measure. Conversely any solution splits along the
same recursion. Indeed the support outside a tight subspace
spans its support complement, so that complement is uniquely
determined. On a strict factor two solutions must be dilates
by Lemma~\ref{sing-log} and \eqref{sing-tan}, since any nontrivial product
in that lemma would give tight summands by separate scaling.
For factors of degrees $q_j$, the remaining scale condition
for unchanged unnormalized data is $\prod_j r_j^{q_j}=1$.
This proves Theorem~\ref{sing-th:inverse}.

\section{Scope and remaining questions}

The two mass ratios in \eqref{AB} are the constraints from
shrinking an initial block and expanding a terminal block of
axes. On the forward side the same rank bounds reduce a
continuous concavity problem to basis products. The scalar
change of variable has an exact obstruction, but the integrated
measure may admit an argument beyond it. In particular for a
general positive even convex $V$ on $\R^d$ the range
$d<\beta<\beta_d$ for $V^{-\beta}$ remains untreated here.
For the inverse problem an ordinary nonsymmetric body can have
nonzero centroid. The optimized cone measure is then different
from its ordinary cone measure. Removing the tilt for general
data is a separate problem.

\appendix
\section*{Supplementary results}
The following two rigidity results concern smooth densities
and do not enter the preceding inverse theorems.

\section{Which measures are hereditarily convex?}\label{rigid}

This section gives a separate converse. The geometry above is
compatible with changes of coordinates. A proposed differential
criterion for several of the resulting inequalities uses a
fixed Euclidean metric. A thin cylinder detects precisely
what this criterion requires.

For $d\mu=e^{-V}dx$, let $L_V u=\Delta u-\nabla V\cdot\nabla u$
and write
\[
 \mathcal E_\eta(u)=\int\big(\|D^2u\|_{\rm HS}^2+
                         D^2V[\nabla u,\nabla u]\big)d\eta,\qquad
 D_\eta=\int(n-x\cdot\nabla V)\,d\eta .
\]
Here $\eta$ is an even probability with log-concave density
relative to $\mu$. In the smooth even log-concave case the
hereditary convexity criterion of \cite[Definition 8]{CE} is
\begin{equation}\label{hc}
  \mathcal E_\eta(u)D_\eta\ge\left(\int L_Vu\,d\eta\right)^2
\end{equation}
for every such $\eta$ and even smooth admissible $u$, using
the convention of that definition in the degenerate case.

\begin{theorem}\label{rigidity}
An even measure on $\R^n$ with density $e^{-V}$,
$V\in C^2(\R^n)$ convex and finite, is hereditarily convex
if and only if $V$ is radial. For necessity it suffices to
test restrictions to centered solid cylinders and smooth even
functions there. For $n\ge2$ an arbitrarily small anisotropic
perturbation of a standard Gaussian can violate \eqref{hc}.
\end{theorem}
\begin{proof}
Sufficiency follows from \cite[Proposition 9]{CE}. If $V(x)=w(|x|)$,
$w$ is nondecreasing and convex on $[0,\infty)$ and $w(e^t)$
is convex. In dimension one radiality is automatic.

Fix a unit vector $e$. If $V$ is constant along $\R e$,
each point there is a global minimum, so its gradient vanishes.
In the remaining case write $x=se+y$, $y\perp e$,
$k=n-1$. Restrict $\mu$ to $|s|<R$, $|y|<\varepsilon$,
and normalize. These are admissible log-concave restrictions.
Smooth convex supports suffice by approximation on each fixed
compact cylinder. Test with
\[
             u_\delta(se+y)=|y|^2/2+\delta\, y\cdot g(s)
\]
for any odd smooth compactly supported $g:\R\to e^\perp$.
First let $\varepsilon\to0$ for fixed $R$. All integrands
converge in average to their restrictions to the line by
continuity. There the Hessian has normal block $I_k$, zero
axial entry, and mixed entries $\delta g'$. The gradient is
$\delta g$. Next let $R\to\infty$ and denote expectation for
the line density proportional to $e^{-V(se)}$ by $\E_e$.
The line density decays at least exponentially since $V(se)$
is even, convex and nonconstant in $s$.
Integration by parts gives $\E_e[s\,\partial_e V(se)]=1$.
Thus $D_\eta\to k$ in the two limits and \eqref{hc} gives
\[
 k(k+\delta^2 Q_g)\ge(k-\delta m_g)^2,\quad
 \begin{cases}
 Q_g=\E_e[2|g'|^2+D^2V(se)[g,g]],\\
 m_g=\E_e[\nabla V(se)\cdot g(s)] .
 \end{cases}
\]
Equality at zero and both signs of $\delta$ force $m_g=0$.
The transverse gradient on the line is continuous and odd.
It therefore vanishes identically. Varying $e$ proves that all
spherical derivatives vanish. Conversely if $m_g\ne0$, one
fixed small $\delta$ of the opposite sign gives strict failure
already on a finite cylinder. Taking a positive quadratic form
with two distinct eigenvalues, as close to the identity as
desired, finishes the proof.
\end{proof}

This answers Question~15 of \cite{CE} negatively. The related
anisotropic Gaussian obstruction in \cite[Section 3.2]{LogBL}
concerns a different pointwise rank-one correction integrated
against the original measure. Here varying the restriction
forces a full classification. In particular a change of linear
coordinates can make \eqref{hc} valid exactly for potentials
that become radial under such a change.

\subsection{No loss depending only on the dimension suffices}

There is a stronger failure for the weaker denominator $n$.
This also clarifies the role of the coordinate system in using
estimates such as \cite[(112)]{CE}.

\begin{proposition}\label{noloss}
In fixed dimension $n\ge2$ there is no $c_n>0$ such that
$\mathcal E_\eta(u)\ge c_n(\int L_Vu\,d\eta)^2$ for all smooth
even strictly log-concave probabilities in their given Euclidean
coordinates and all their even convex restrictions.
\end{proposition}
\begin{proof}
Take coordinates $(x,y,z)\in\R\times\R\times\R^{n-2}$ and
\[
 V_R=\frac{x^2}{2R^2}+\sqrt{y^2+R^{-2}}+\frac{|z|^2}{2}
            +\text{normalizing constant}.
\]
Restrict to the symmetric parallelepiped
$|x|\le 2R$, $|y-x/R|\le1/4$, $|z|_\infty\le1$.
Let $g$ be smooth, odd, nonnegative on the positive half-line,
nonzero and supported in $1<|s|<3/2$. Set $u=y g(x/R)$.
On the support of its derivatives $|y|\ge3/4$.
The Hessian of $u$ is $O(R^{-1})$ and the two relevant
diagonal entries of $D^2V_R$ are $O(R^{-2})$.
Thus the energy tends to zero. In $(s,y,z)=(x/R,y,z)$
coordinates the normalized restriction converges on a fixed
box with the stated shear to the density proportional to
$\exp(-s^2/2-|y|-|z|^2/2)$. There $L_{V_R}u$ tends to
$-\operatorname{sign}(y)g(s)$, whose limiting integral is
strictly negative. This proves the claim.
\end{proof}
The conclusion concerns arbitrary tests in a fixed metric.
It leaves intact estimates with a chosen normalization, a
specially selected solution of a boundary problem, or an adapted
metric. In particular it presents no obstruction to the geometric
inequality \eqref{DBM}.

\section{Rigidity of power concavity for torsion}\label{tor}

Question~18 of \cite{CE} asks about joint concavity of the
square root of the weighted torsion function. Mar\'in Sola
and Salerno \cite{MS} already gave a Gaussian counterexample.
Here we classify the weights and the powers simultaneously.

Let $d\mu=e^{-V}dx$ with $V$ even, finite, convex and $C^2$.
We allow infinite total mass. On every bounded open symmetric
convex set $K$ let $u_K$ solve $-L_Vu_K=1$ with zero Dirichlet
boundary values. Write
\[
  \tau_\mu(K)=\int_K u_K\,d\mu
   =\sup_{0\ne g\in H^1_0(K)}
      \frac{(\int_K g\,d\mu)^2}{\int_K|\nabla g|^2\,d\mu}.
\]
The formula follows by testing the equation against $g$ and
using Cauchy--Schwarz, with equality at $u_K$.

\begin{theorem}\label{torsion}
For $a>0$, $K\mapsto\tau_\mu(K)^a$ is concave under Minkowski
interpolation for every such pair of sets if and only if $V$ is
constant and $a\le1/(n+2)$. For $b>0$, the function
$(t,x)\mapsto u_{(1-t)K+tL}(x)^b$ is jointly concave for every
pair if and only if $V$ is constant and $b\le1/2$.
\end{theorem}

\begin{proof}
For constant $V$, sufficiency is Borell's theorem \cite{Bor}
and composition with increasing concave powers. The bounds on
the exponents follow by dilation of balls. For general $V$,
joint concavity with any $b>0$ would imply torsional concavity
with $a=1/(n+1/b)$ by Theorem~\ref{pm}, part 1, applied to
$\Phi=u^b$ and $\gamma=1/b$. The functions are even by uniqueness.
It suffices to rule out every $a>0$ when $V$ is nonconstant.

Let $E$ be the space of directions of translation invariance
of $V$, of dimension $k$. On $E^\perp$ its restriction $U$
has a bounded sublevel with interior. Otherwise a closed
symmetric unbounded sublevel there contains a line by convexity
and compactness of directions. A convex function bounded above
on a line is invariant along it throughout the space. Indeed
one can approximate any translate of $x$ along that line by
convex combinations of $x$ and distant points on the line,
giving one inequality, and then reverse the translation.
This contradicts maximality of $E$. Hence $d\nu=e^{-U}dy$ has
exponential tails on $E^\perp$, of positive dimension.

In the decomposition $E^\perp\oplus E$ take
$K_{r,M}=rB_{n-k}\times M B_k$, where $B_j$ denotes the open
unit ball. Omit the second factor if $k=0$. Slicing the
variational formula in the first factor and using Cauchy--Schwarz
in the second gives
\[
      \tau_\mu(K_{2,M})\le |M B_k|\,\tau_\nu(2B_{n-k})\le CM^k .
\]
For $R>2$ use as test function a product of cutoffs on the
two balls, equal to one on the half-size balls and decreasing
linearly to zero at their boundaries. Its integral is at least
$cM^k$. Its energy is at most
$CM^k(e^{-cR}+M^{-2})$ by the tail estimate and the gradient
bounds. Thus for $M$ sufficiently large depending on $R$,
\[
       \tau_\mu(K_{R,M})\ge c M^k e^{cR}
\]
with constants independent of both radii. When $k=0$ the term
$M^{-2}$ is absent. On the other hand, concavity along $r$ at
fixed $M$ and positivity at $r=1$ would imply
\[
   \tau_\mu(K_{R,M})^a\le (R-1)\tau_\mu(K_{2,M})^a .
\]
Cancelling $M^{ka}$ contradicts exponential growth. The use of
a second radius allows the same argument for weights of infinite
mass with flat directions.
\end{proof}

\par\medskip
\noindent\textbf{Use of AI.}
OpenAI Codex was used extensively for literature searches,
mathematical exploration, argument development and writing.
AI generated substantial parts of the mathematics and text
under human direction. Parts of this work have been checked
and understood by a human. This preprint has not undergone
independent peer review or formal verification.

\end{document}